\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=5.65in,textheight=8.5in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Continuum many countable distributive fractal lattices},pdfauthor={Peiwei Wu and Qian Peng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\N}{\mathbb N}
\newcommand{\D}{\mathcal D}
\newcommand{\U}{\mathcal U}
\newcommand{\C}{\mathcal C}
\title{Continuum many countable distributive fractal lattices}
\author{Peiwei Wu}
\author{Qian Peng}
\thanks{Corresponding author: Qian Peng, \texttt{qianpeng@student.unimelb.edu.au}.}
\date{December 2, 2026}

\begin{document}
\begin{abstract}
There are exactly $2^{\aleph_0}$ isomorphism types of countably infinite
distributive lattices isomorphic to each of their nontrivial closed intervals.
This gives the exact count for the distributive variety in a problem of
Cz\'edli. For each set $S$ of natural numbers we construct a product of
finite posets that is isomorphic to each of its nonempty clopen convex
subsets. Its lattice of clopen upper sets is countable and has the required
interval isomorphisms. The widths of diamond intervals in the ordered
space of its prime filters recover $S$.
\end{abstract}
\maketitle

\section{Counting interval-isomorphic lattices}

A lattice $L$ is \emph{fractal} if every closed interval $[a,b]$ with
$a<b$ is isomorphic to $L$. A nontrivial fractal lattice is bounded,
since it is isomorphic to an interval with endpoints. The rational chain
$[0,1]\cap\mathbb Q$ and the countable atomless Boolean algebra are two
countably infinite examples. Cz\'edli \cite[Theorem~1.5(2)]{C} exhibited
four distributive examples of cardinality at most $\aleph_0$, including
the two-element lattice. His Problem~1.6(3) asks for the number of countable
generators of a given lattice variety satisfying a specified form of interval
self-similarity. We determine that number for the variety $\D$ of
distributive lattices.

\begin{theorem}\label{thm:count}
There are exactly $2^{\aleph_0}$ isomorphism types of countably infinite
bounded distributive fractal lattices.
\end{theorem}

Rajendiran \cite{R} asked for continuum many countably infinite fractal
lattices without specifying a variety. In his answer Kearnes proposed
varying the coefficient field in a family of modular lattices, leaving
open whether different fields give different lattices. Our examples lie
in $\D$. To distinguish them, we encode a subset of $\N$ in the finite
intervals of the poset of prime filters.

The upper bound of Theorem~\ref{thm:count} holds for every class of
countably infinite lattices. Transfer the order of each representative to
$\N$ along a bijection. Equal binary relations give isomorphic lattices,
and $\N^2$ has only $2^{\aleph_0}$ subsets. For the lower bound, two
requirements pull in opposite directions. Every nontrivial interval must
retain the whole lattice, yet some feature of it must vary across the
family. We meet both requirements on the dual side. Repeated finite
factors will make the dual space absorb a convex restriction. A diamond
of width at least three in a product can come only from one factor, so
these widths will still distinguish the spaces.

\begin{corollary}\label{cor:beta}
For each of Cz\'edli's four choices of $\beta$ in Problem~1.6(3), the
number of isomorphism types of countable $\beta$-fractals generating
$\D$ is $2^{\aleph_0}$.
\end{corollary}
\begin{proof}
Every nontrivial distributive lattice generates $\D$. An isomorphism from
a bounded lattice onto an interval takes its bounds to the endpoints.
Thus each lattice in Theorem~\ref{thm:count} is also a quasifractal, a
$0$--$1$-semifractal and a semifractal
\cite[Definitions~1.1--1.2]{C}. The same coding bound applies to all
three classes, with at most countably many additional finite types.
\end{proof}

\section{Which diamonds survive a product?}

Write $D_k$ for the finite poset with a bottom, a top, and $k$ pairwise
incomparable elements strictly between them. We use these posets as
intervals of a dual space. For $S\subseteq\N=\{0,1,2,\ldots\}$, call a
poset \emph{$S$-admissible} if every interval of type $D_{n+3}$ in it
has $n\in S$. An order-convex subset of a poset contains every point
between two of its points.

\begin{lemma}\label{lem:diamond}
The class of $S$-admissible posets is closed under order-convex subposets
and arbitrary products.
\end{lemma}
\begin{proof}
Convexity leaves unchanged the interval between two of the retained
points. For the product claim, consider first two factors and endpoints
$(a,c)<(b,d)$ that differ in both coordinates. If $a<x<b$, the interior
contains $(x,c)<(b,c)$. If $c<y<d$, it contains $(a,y)<(a,d)$.
If both coordinate intervals are two-element chains, their product has
exactly two interior points. These cases exclude every $D_k$ with
$k\geq3$.

In an arbitrary product, single out any coordinate at which the endpoints
differ and group all other coordinates together. The preceding argument
shows that a $D_k$ interval with $k\geq3$ varies in that coordinate alone.
Its width already occurs in the corresponding factor.
\end{proof}

Take one representative of every isomorphism type of nonempty finite
$S$-admissible poset and write $\C_S$ for this countable collection. Give
each factor its discrete topology and form the product with coordinatewise
order
\[
              X_S=\prod_{P\in\C_S}\prod_{m\in\N}P.
\]
The only interval of $D_{n+3}$ with at least three interior points is
the whole poset. Consequently $D_{n+3}$ occurs as a factor whenever
$n\in S$. Varying just this factor gives an interval of that type in $X_S$.
Conversely, Lemma~\ref{lem:diamond} excludes every forbidden width. Thus
\begin{equation}\label{eq:signature}
 S=\{n\in\N : X_S\text{ has an interval of type }D_{n+3}\}.
\end{equation}
For example, the products for $S=\varnothing$ and $S=\{0\}$ differ
already on the presence of $D_3$. Both contain $D_2$, since two
two-element chain factors produce a square. Figure~\ref{fig:diamond} shows why $D_3$ is the first width usable in
\eqref{eq:signature}.

\begin{figure}[htb]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(198,56)
  \put(36,5){\line(1,1){22}}\put(36,5){\line(-1,1){22}}
  \put(14,27){\line(1,1){22}}\put(58,27){\line(-1,1){22}}
  \put(36,5){\circle*{3}}\put(36,49){\circle*{3}}
  \put(14,27){\circle*{3}}\put(58,27){\circle*{3}}
  \put(161,5){\line(1,1){22}}\put(161,5){\line(-1,1){22}}
  \put(139,27){\line(1,1){22}}\put(183,27){\line(-1,1){22}}
  \put(161,5){\line(0,1){44}}
  \put(161,5){\circle*{3}}\put(161,49){\circle*{3}}
  \put(139,27){\circle*{3}}\put(161,27){\circle*{3}}\put(183,27){\circle*{3}}
\end{picture}
\caption{On the left, $D_2$ arises from two chain coordinates. On the
right, all three middle points of a $D_3$ must come from one coordinate.}
\label{fig:diamond}
\end{figure}

\section{How the product absorbs an interval}

For an ordered space $X$, let $\U(X)$ denote its lattice of clopen upper
sets, with union as join and intersection as meet. In a product of finite
discrete posets, a clopen set is determined by finitely many coordinates.
Indeed, any clopen set is compact and is covered by the basic cylinders
it contains, so finitely many cover it. Conversely, every set supported
on finitely many coordinates is clopen. It follows that $L_S=\U(X_S)$
is countable. It is infinite because the upper cylinders selecting the top
in the separate two-element chain factors are distinct.

\begin{lemma}\label{lem:absorb}
Every nonempty clopen order-convex subset $E$ of $X_S$ is order-isomorphic
and homeomorphic to $X_S$ by the same map.
\end{lemma}
\begin{proof}
Take a finite set of coordinates supporting $E$, with product $P$, and
call the complementary product $Y$. Thus $X_S=P\times Y$ and
$E=A\times Y$ for a nonempty subset $A$ of $P$. Fix a point of $Y$.
Comparison in this slice shows that $A$ is order-convex in $P$.
Lemma~\ref{lem:diamond} makes $P$ and hence $A$ admissible, so $A$ is
isomorphic to a factor in $\C_S$. Removing finitely many coordinates
has left infinitely many copies of every factor in $Y$. Reindexing each
collection of copies identifies $X_S$ with $A\times Y$. The finite
factor identifications and the permutation of coordinates are
order-isomorphisms and homeomorphisms.
\end{proof}

One small restriction illustrates the choice of factors. In two
two-element coordinates, take $V$ to be the complement of the bottom
of the square and $U$ to consist of its top. The difference $V\setminus U$
is a two-element antichain. Thus even a restriction of two chain factors
may require a single factor of another order type. The collection $\C_S$
already contains that antichain and every other finite convex subset
arising this way.

\begin{lemma}\label{lem:fractal}
If $U\subsetneq V$ in $L_S$, then $[U,V]\cong L_S$.
\end{lemma}
\begin{proof}
The difference $E=V\setminus U$ is nonempty, clopen and order-convex.
Indeed, if $x\leq z\leq y$ with $x,y\in E$, then $z\in V$ by upward
closure, and $z\in U$ would imply $y\in U$. Restriction to $E$ and extension by $U$ give inverse order-isomorphisms
\[
  W\longmapsto W\cap E \quad ([U,V]\to\U(E)),\qquad
  B\longmapsto U\cup B \quad (\U(E)\to[U,V]).
\]
For the reverse map, a point above $b\in B$ belongs to $V$, and either
belongs to $U$ or stays in $E$, where $B$ is upper. A clopen subset of
the clopen space $E$ is clopen in $X_S$. Finally
Lemma~\ref{lem:absorb} gives $\U(E)\cong\U(X_S)$.
\end{proof}

\section{Reading the widths from the lattice}

We need to recognize \eqref{eq:signature} from $L_S$ alone. The following
instance of Priestley duality \cite{P} has a direct proof on finite
coordinates. A proper prime filter contains the top, omits the bottom,
is closed under finite meets and upward passage, and contains one of
$U,V$ whenever it contains $U\vee V$.

\begin{lemma}\label{lem:recover}
For a product $X$ of nonempty finite posets, the map
$x\mapsto\{U\in\U(X):x\in U\}$ is an order-isomorphism from $X$ to
the proper prime filters of $\U(X)$ ordered by inclusion.
\end{lemma}
\begin{proof}
First take a single finite poset $P$. A proper prime filter of its upper
sets has a least member $A$, the intersection of all its members.
Since $A$ is nonempty and is the union of the principal upper sets
$\mathord{\uparrow}a$ for $a\in A$, primeness puts one such set in the
filter. Minimality gives $A=\mathord{\uparrow}a$, so the filter consists
precisely of the upper sets containing $a$. The point $a$ is unique.

Given a proper prime filter on $\U(X)$, restrict it to upper cylinders on
each coordinate to obtain points $x_i$. On a finite coordinate block the
same argument gives evaluation at a point of that block. By uniqueness
its coordinates are the corresponding $x_i$. Every clopen upper set
comes from some finite block, so the original filter is evaluation at
$x=(x_i)$. Conversely, evaluation at any point gives a proper prime
filter. If $x\leq y$, every upper set containing $x$ contains $y$.
If $x_i\nleq y_i$, the cylinder defined by $\mathord{\uparrow}x_i$
separates $x$ from $y$, proving order reflection.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:count}]
Each $L_S$ is a countably infinite bounded distributive lattice and is
fractal by Lemma~\ref{lem:fractal}. A lattice isomorphism $L_S\cong L_T$
induces an inclusion-preserving bijection of the proper prime filters.
By Lemma~\ref{lem:recover} it therefore gives an order-isomorphism
$X_S\cong X_T$. Equation~\eqref{eq:signature} forces $S=T$. Thus the
sets of natural numbers index a family attaining the upper bound.
\end{proof}

\paragraph{Formal verification.}
The \href{https://doi.org/10.5281/zenodo.24746349}{Lean supplement}
proves the exact count in an equivalent form. A family of pairwise
nonisomorphic countably infinite bounded distributive fractal lattices
indexed by $I$ exists if and only if $I$ embeds in $\mathcal{P}(\N)$.
The declaration \texttt{FractalLattices.exactSpectrum} combines the
construction with the coding of countably infinite order relations.
The \href{https://github.com/zxcipo753/countable-distributive-fractal-lattices/tree/v1.1.1}{versioned source}
includes build instructions. The \href{https://doi.org/10.5281/zenodo.24736831}{first archived version}
contains the construction.

\paragraph{Author contributions and use of AI.}
Peiwei Wu and Qian Peng present this work jointly. Codex developed
the finite-poset construction and its proof, wrote the Lean
formalization, checked the cited sources, and drafted and revised the manuscript.

\end{document}